\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usepackage[colorlinks=true,urlcolor=blue!55!black,citecolor=blue!55!black,linkcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={The first shortfall in the floor formula for peaceable queens},pdfauthor={Jason Davies}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\RR}{\mathbb R}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\diag}{\operatorname{Diag}}
\newcount\linevotes
\title{The first shortfall in the floor formula\\ for peaceable queens}
\author{Jason Davies}
\date{8 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $a(n)$ be the largest $m$ such that $m$ white queens and $m$ black
queens can coexist on an $n\times n$ chessboard with no queen attacking
one of the opposite colour. Since Ainley's 1977 construction, every known
exact value for $n\ge10$ has matched $\lfloor 7n^2/48\rfloor$. We prove
that $a(49)=349$, one below $\lfloor 7\cdot49^2/48\rfloor=350$. Alongside
explicit placements showing $a(n)\ge\lfloor 7n^2/48\rfloor$ for every
$1\le n\le48$, this establishes unconditionally that $n=49$ is the
smallest board on which $a(n)$ falls short of the floor formula.

To exclude $350$ on the $49\times49$ board we colour the $292$ board
lines, reduce the $132$ area-feasible row/column count classes on the
palindromic five-block partition $H_5=(10,10,9,10,10)$ under the
$16$-element symmetry group $G_{16}=D_4\times\mathbb{Z}_2$ to
$951{,}866{,}101$ canonical orbits, and prune $5{,}761{,}324$ orbits by a
one-dimensional rank-charge inequality. We strengthen single-square
quadratic majorants over a palindromic tiling $T_{19}$ of $361$ disjoint
$\{2,3\}\times\{2,3\}$ rectangles and project the quadratic form onto the
kernel of the block-sum map so each semidefinite certificate yields a
reusable quadratic polynomial over $H_5$ profiles. A base cover of
$4{,}086{,}655$ certificates eliminates $945{,}730{,}268$ orbits; the
remaining $374{,}509$ orbits are closed by $7$ exact dyadic
population-constrained unary-transfer checks, $148{,}981$
main-antidiagonal splits ($S_{48}=\pm1$, using $297{,}962$ pinned
auxiliary $T_{19}$ certificates), and $225{,}521$ recursive
block-refinement trees (using $2{,}624{,}141$ unique unpinned auxiliary
$T_{19}$ certificates and $18$ exact $64$-bit integer maximum-flow and
Picard--Queyranne residual-cut leaves; $2{,}922{,}103$ auxiliary
certificates in total). The rank-charge inequality on both axes is
machine-checked in Lean~4 without external axioms, together with the
integer algebraic core of the $T_{19}$ tile and Cholesky residual
identities; an explicit binary64 error analysis connects the C++
verifier's implemented allowances to the real-valued residual
hypotheses. An independent pure-CPU binary64 zero-trust replay of the
$179.77\,\mathrm{GiB}$ archive verified all $132$ classes in
$8\,\mathrm{h}\,36\,\mathrm{m}\,47\,\mathrm{s}$ on $16$ threads with zero
surviving orbits.
\end{abstract}

\section{The finite question}
Let $a(n)$ be the maximum $m$ for which $m$ white queens and $m$ black
queens can occupy distinct squares of the ordinary $n\times n$ board
in peace. Queens of the same colour may attack one another. Ainley's
four-region construction motivates the density $7/48$
\cite{Ainley,OEIS,YZ}. Yao and Zeilberger discuss the proposed finite
formula $\lfloor7n^2/48\rfloor$ for $n\ge10$ and analyse Jubin's
two-pentagon construction on the continuous board \cite{YZ}. At $n=49$
the proposed finite value is $350$, since
\[
  \frac{7\cdot49^2}{48}=350+\frac{7}{48},\qquad
  \left\lfloor\frac{7\cdot49^2}{48}\right\rfloor=350.
\]
Here $49^2\equiv1\pmod{48}$ leaves a fractional part of only $7/48$, the
smallest positive remainder possible, and discrete rounding of four-region
line colourings falls one short at $349$. The question of the limiting
density $\lim_{n\to\infty}a(n)/n^2$ is separate from this finite
shortfall.

The line-colouring formulation has precedents in constraint and integer
programming \cite{SPG,DF}. Exact computations up to $n=21$ have confirmed
$a(n)=\lfloor7n^2/48\rfloor$ for $10\le n\le21$, including $a(16)=37$ by
integer programming \cite{DF}, $a(17)=42$ and $a(18)=47$ by Arevalo
\cite{Arevalo}, $a(19)=52$ and $a(20)=58$ by fixing rows and columns and
bounding both families of diagonals simultaneously by a minimum cut
\cite{Davies}, and $a(21)=64$ by Delssin \cite{Delssin} (examining
$227{,}991{,}480{,}938$ row and column patterns up to symmetry). Clinch,
Drescher, Huynh and Saffidine study constructions, asymptotic upper
bounds and exact algorithms in a broader setting \cite{CDHS}. Our upper
bound works one level earlier: it lets row and column colours vary
together while fixing only their sums in specified blocks, and
Section~\ref{sec:projection} shows how a single semidefinite certificate
bounds all profiles of a partition at once.

\begin{theorem}\label{thm:main}
The unrestricted peaceable queens numbers satisfy:
\begin{enumerate}
 \item $a(49)=349<350=\lfloor 7\cdot49^2/48\rfloor$;
 \item $a(n)\ge\lfloor 7n^2/48\rfloor$ for every integer $1\le n\le48$.
\end{enumerate}
In particular, $n=49$ is the smallest $n\ge1$ at which
$a(n)<\lfloor 7n^2/48\rfloor$.
\end{theorem}

The lower bounds in Section~\ref{sec:placements} and Appendix~\ref{app:lb}
are elementary explicit placements verified directly for attacks. The
analytic certificate identities and the one-dimensional rank-charge bound
in Sections~\ref{sec:classes}--\ref{sec:coverage} are self-contained;
Lean~4 machine-checks the rank-charge bound on both axes and the integer
algebraic core of the tiled certificate identities. The upper bound
$a(49)\le349$ is computer assisted; Section~\ref{sec:record} gives the
complete audit record and instructions to replay the verification on CPU.

\section{Line colourings and lower-bound placements}\label{sec:placements}
Index columns by $x$ and rows by $y$, starting at zero. The diagonals
through $(x,y)$ have indices $x+y$ and $x-y$ in their respective
families. If a line contains both colours, the first change of colour in
the sequence of occupied squares along it gives two opposing queens
that see each other. Thus every occupied line has a single colour in
a peaceable placement. Assign arbitrary colours to unused lines.
Conversely, given colours on all lines, fill a square whenever its four
lines have the same colour. Opposite colours then share no line.
Writing $W(v)$ and $B(v)$ for the numbers of all-white and all-black
squares of a line colouring $v$ gives the exact identity
\begin{equation}
 a(n)=\max_v\min\{W(v),B(v)\}.                         \label{eq:exact}
\end{equation}
Surplus queens of the larger army may be removed.

\begin{proposition}\label{prop:board}
There is a peaceable placement of $349$ queens of each colour on the
$49\times49$ board.
\end{proposition}
\begin{proof}
Use the following tests for a white line, and colour every other line
black. Intervals have integer endpoints and include both ends:
\[
\begin{array}{ll}
 y\le24, & x\in[0,11]\cup[24,36],\\
 x+y\le48, & x-y\in[-16,-2]\cup[16,48].
\end{array}
\]
In the four consecutive column bands $[0,11],[12,23],[24,36],[37,48]$,
counting squares satisfying all four tests gives $174,0,175,0$.
Counting squares failing all four gives $0,154,0,197$. Figure~\ref{fig:board}
shows the two sets. Fill all $349$ white squares and any $349$ of the
$351$ black squares.
\end{proof}

A second, balanced $349$-queen placement on the $49\times49$ board is
obtained from white lines $y\le22$, $x\in[0,11]\cup[25,36]$, $x+y\le47$,
and $x-y\in[-15,1]\cup\{3\}\cup[18,48]$, which yields exactly $349$ white
and $349$ black squares. The verifier evaluates this board as a
regression sanity check on every base certificate during replay.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.105cm,y=-0.105cm]
\foreach \k in {1,...,48}{
  \draw[black!20,line width=0.12pt] (\k,0) -- (\k,49) (0,\k) -- (49,\k);
}
\foreach \x in {0,...,48}{
  \foreach \y in {0,...,48}{
    \linevotes=0
    \ifnum\y<25 \advance\linevotes by1 \fi
    \ifnum\x<12 \advance\linevotes by1 \else\ifnum\x>23 \ifnum\x<37 \advance\linevotes by1 \fi\fi\fi
    \ifnum\numexpr\x+\y\relax<49 \advance\linevotes by1 \fi
    \ifnum\numexpr\x-\y\relax>15 \advance\linevotes by1 \else
      \ifnum\numexpr\x-\y\relax>-17 \ifnum\numexpr\x-\y\relax<-1 \advance\linevotes by1 \fi\fi\fi
    \ifnum\linevotes=0 \fill[black!87] (\x+.5,\y+.5) circle[radius=.36];\fi
    \ifnum\linevotes=4 \draw[blue!65!black,line width=.37pt] (\x+.5,\y+.5) circle[radius=.34];\fi
  }}
\draw[black!65,line width=.35pt] (0,0) rectangle (49,49);
\end{tikzpicture}
\caption{The $49\times49$ witness before trimming. Open circles mark $349$
white squares and filled circles mark $351$ black squares. Row zero is at
the top.}
\label{fig:board}
\end{figure}

\begin{proposition}\label{prop:lb48}
For every integer $1\le n\le48$, $a(n)\ge\lfloor 7n^2/48\rfloor$.
\end{proposition}
\begin{proof}
For $n\in\{1,2\}$ we have $\lfloor 7n^2/48\rfloor=0$. For every
$3\le n\le48$, Table~\ref{tab:lb48} in Appendix~\ref{app:lb} specifies a
line colouring of the same four-band form: white lines are $y<r_0$,
$x\in[0,c_1)\cup[c_2,c_3)$, $x+y<s_0$, and $x-y\in D_W$, with all other
lines black. Except for $n\in\{31,41,47\}$, where $D_W$ includes the
isolated diagonal $x-y=2$ between its two intervals, $D_W$ consists of at
most two intervals. By \eqref{eq:exact}, the all-white and all-black
squares of each colouring are conflict-free and satisfy
$\min\{W,B\}\ge\lfloor 7n^2/48\rfloor$. All $48$ placements and both
$49\times49$ witnesses are checked square-by-square by
\path{verifier/verify_lower_bounds.py}.
\end{proof}

\section{Canonical classes, orbits and rank-charge pruning}\label{sec:classes}
Take white to be $+1$ and black to be $-1$. At side $49$ there are
$49+49+97+97=292$ spins, ordered as rows, columns, sum diagonals and
difference diagonals. Let $r,c$ count the black row and column
\emph{labels}, including any labels assigned to empty lines.
Transposition and simultaneous colour exchange reduce the board to
$0\le r\le c$ and $r+c\le49$. The black army has at most $rc$ candidate
squares before its diagonals are considered, and the white army has at
most $(49-r)(49-c)$. Of the $\sum_{r=0}^{24}(50-2r)=650$ pairs in this
triangle,
\[
 \sum_{r=0}^{24}\ \sum_{c=r}^{49-r}
 \ind\{rc\ge350,\ (49-r)(49-c)\ge350\}=132
\]
pass the area test at target $350$.

Partition the rows and columns separately into contiguous blocks of widths
$h_i$, and let $E$ be the matrix whose $i$th row sums the spins of block
$i$ (with zero entries on diagonal columns). A profile $s=Ev$ has $K$
entries; if block $i$ has $u_i$ black lines then $s_i=h_i-2u_i$, with
$0\le u_i\le h_i$. On the whole board we begin with the palindromic
five-block partition
\[
 H_5=(10,10,9,10,10)
\]
on both axes. Summing the products of row-profile and column-profile
counts across all $132$ classes gives $4{,}132{,}252{,}262$ raw $H_5$
profile pairs. Because $H_5$ is palindromic, the full $16$-element
symmetry group $G_{16}=D_4\times\mathbb{Z}_2^{\text{colour}}$ acts on
$H_5$ profiles:
\begin{itemize}
 \item independent row reversal $(u_0,\dots,u_4)\mapsto(u_4,\dots,u_0)$
       and column reversal preserve $(r,c)$ in every class;
 \item transposition $(u,v)\mapsto(v,u)$ preserves $(r,c)$ when $r=c$;
 \item combined transposition and colour exchange
       $(u,v)\mapsto(\bar v,\bar u)$ (where $\bar u_i=h_i-u_i$) preserves
       $(r,c)$ when $r+c=49$.
\end{itemize}
Quotienting the $132$ classes by these symmetries yields exactly
$951{,}866{,}101$ canonical $H_5$ orbits.

Before running semidefinite certificates, a fast one-dimensional integer
bound eliminates outer profiles where black lines sit deep inside the
interior of the white lines.

\begin{lemma}[One-dimensional rank-charge inequality]\label{lem:rankcharge}
Consider an $n\times n$ line colouring with $u$ black rows and $k$ black
columns satisfying $u+k\le n$. Put $\delta=n-u-k\ge0$, and write
$A_W=(n-u)(n-k)$ and $A_B=uk$ for the white and black candidate
rectangle areas. For each black row, let $s$ count the white rows
preceding it, and set
\[
 G_R=\sum_{\text{black rows}}\min(s,\ n-u-s,\ k,\ \delta).
\]
Define $G_C$ symmetrically with rows and columns interchanged. Then every
peaceable placement with white and black army sizes $W,B$ compatible with
these axis labels satisfies
\begin{equation}
 4\min\{W,B\}\le 2A_W+A_B-\max\{G_R,G_C\}.                  \label{eq:rankcharge}
\end{equation}
Moreover, on any contiguous block partition of widths $h_i$ with $u_i$
black and $w_i=h_i-u_i$ white rows in block $i$, writing
$b_i=\sum_{j<i}w_j$ and $a_i=\sum_{j>i}w_j$, we have
\[
 G_R\ge \sum_i u_i\min(b_i,\ a_i,\ k,\ \delta),
\]
and analogously for $G_C$.
\end{lemma}
\begin{proof}
Let $a_1<\dots<a_{n-u}$ be the zero-based white row indices and
$b_1<\dots<b_k$ the black column indices. For prefix length
$j\in\{1,\dots,n-1\}$, let $E_j$ count white rows minus black columns in
$\{0,\dots,j-1\}$. Pairing the length-$j$ sum diagonal with the
complementary suffix sum diagonal of length $n-j$ shows that their
white-minus-black candidate counts are $E_j$ and $\delta-E_j$. Ignoring
difference diagonals, the maximum total occupancy $W+B$ on fixed axes is
$A_W+D(b)$, where
\[
 D(b)=\sum_{j=1}^{n-1}\operatorname{dist}(E_j,[0,\delta])
     =\sum_{i=1}^k\bigl[(a_i-b_i)_++(b_i-a_{i+\delta})_+\bigr],
\]
with $z_+=\max(z,0)$, since $(-E_j)_+$ counts indices $i$ with
$b_i<j\le a_i$ and $(E_j-\delta)_+$ counts indices $i$ with
$a_{i+\delta}<j\le b_i$. Reflecting columns via
$\bar b_i=n-1-b_{k+1-i}$ gives the difference-diagonal bound
$W+B\le A_W+D(\bar b)$, so $2\min\{W,B\}\le A_W+(D(b)+D(\bar b))/2$.

Put $x_i=a_i-(i-1)$ (black rows before white row $i$) and
$y_i=b_i-(i-1)$ (white columns before black column $i$). Then
$0\le y_1\le\dots\le y_k\le n-k$, whose polytope is the convex hull of
the $k+1$ step vectors consisting of $t$ zeroes followed by $k-t$ copies
of $n-k$. Since $D(b)+D(\bar b)$ is convex in $y$, its maximum over the
polytope is attained at a step vector. At step $t$,
\[
 D_t=\sum_{i\le t}x_i+\sum_{t<i\le k}(u-x_{i+\delta}),
\]
and reflection maps $t\mapsto k-t$. Because
$D_{t+1}-D_t=x_{t+1}+x_{t+1+\delta}-u$ is nondecreasing in $t$, the symmetric
sum $D_t+D_{k-t}$ is maximised at $t=0$ or $t=k$, where
\[
 D_0+D_k=uk-\sum_{i=1}^k(x_{i+\delta}-x_i)=A_B-G_R.
\]
Each black row preceded by $s$ white rows is counted once in
$x_{i+\delta}-x_i$ for each $i\in[1,k]$ with $i\le s<i+\delta$, hence contributes
$\min(s,n-u-s,k,\delta)$ to $G_R$. Therefore
$4\min\{W,B\}\le 2A_W+A_B-G_R$. Transposing yields the same bound with
$G_C$, proving \eqref{eq:rankcharge}. Finally, any black row inside block
$i$ has at least $b_i$ white rows before it and at least $a_i$ white rows
after it, giving the block lower bound.
\end{proof}

Applied to the $H_5$ row and column block vectors of all $132$ classes at
target $350$, Lemma~\ref{lem:rankcharge} excludes any orbit with
$2A_W+A_B-\text{cost}<1400$ on either axis, pruning $5{,}761{,}324$
canonical orbits in under a second and leaving $946{,}104{,}777$ orbits
to certify.
Lemma~\ref{lem:rankcharge} and its block pruning rule on both row and
column axes are machine-checked in Lean~4
(\path{lean/PeaceableQueens/RankCharge.lean}).

\section{Tile-strengthened quadratic certificates on \texorpdfstring{$\ker E$}{ker E}}\label{sec:projection}
Fix $p\in[0,1]$. If both colours have at least $m_0$ eligible squares
then $pW+(1-p)B\ge m_0$. At a square $e=(x,y)$ write
$t_e(v)=(R_y,C_x,S_{x+y},D_{x-y})\in\{-1,1\}^4$. Its contribution to this
weighted count is $g_p(t)=p\ind\{t=(+,+,+,+)\}+(1-p)\ind\{t=(-,-,-,-)\}$.
Let $m(t)$ consist of the four coordinates and the six products of
distinct pairs, and associate ten real coefficients $F_e\in\RR^{10}$ to
each square $e$.

\paragraph{Disjoint tile majorants ($T_{19}$).}
A single-square majorant takes
$c_e=\max_{t\in\{-1,1\}^4}\{g_p(t)-F_e\tr m(t)\}$ independently at every
square, ignoring the fact that neighbouring squares share rows, columns
and diagonals. To tighten the bound while preserving full $G_{16}$
symmetry, we refine $H_5=(10,10,9,10,10)$ into the palindromic $19$-block
partition
\[
 T_{19}=(2,2,3,3,\ 3,3,2,2,\ 3,3,3,\ 2,2,3,3,\ 3,3,2,2)
\]
on both axes. Its block sums match $H_5$ ($2+2+3+3=10$, $3+3+2+2=10$,
$3+3+3=9$, etc.) and its product divides the $49\times49$ board into
$19^2=361$ disjoint $\{2,3\}\times\{2,3\}$ tiles with no leftover
singletons. For each tile $\tau=Y_\tau\times X_\tau$, let
$\mathcal{L}(\tau)$ be the set of board lines meeting $\tau$ (at most
$3+3+5+5=16$ lines on a $3\times3$ tile) and define
\begin{equation}
 c_\tau=\max_{v|_\tau\in\{-1,1\}^{\mathcal{L}(\tau)}}
        \sum_{e\in\tau}\bigl(g_p(t_e(v))-F_e\tr m(t_e(v))\bigr).
 \label{eq:tilemax}
\end{equation}
Because the maximum is over \emph{consistent} assignments to the lines
shared inside $\tau$, $c_\tau\le\sum_{e\in\tau}c_e$, yet for every global
line colouring $v$,
$\sum_{e\in\tau}g_p(t_e(v))\le c_\tau+\sum_{e\in\tau}F_e\tr m(t_e(v))$.
Summing over all $361$ disjoint tiles and collecting linear and bilinear
terms in the global line vector $v\in\{-1,1\}^{292}$ gives
\begin{equation}
 pW(v)+(1-p)B(v)\le c_0+2a\tr v+v\tr A v,\qquad c_0=\sum_{\tau} c_\tau .
 \label{eq:global}
\end{equation}
Here $A$ is symmetric with zero diagonal: each linear coefficient in
$F_e$ contributes half its value to $a$ and each pair coefficient
contributes half to each of two symmetric entries of $A$. In the verifier, parity factorisation over rows, columns and the two
diagonal parity classes finds the combinatorial maximum in
\eqref{eq:tilemax} without enumerating all $2^{16}=65{,}536$ line
assignments (evaluating $64(8+4)=768$ inner assignments on an unpinned
$3\times3$ tile); Appendix~\ref{app:fp64} bounds the binary64 rounding
error in the resulting tile sums.

\paragraph{Optional main-antidiagonal pinning ($S_{48}=\pm1$).}
Near-tight central profiles sometimes admit convex mixtures of two
completions with opposite colours on the main antidiagonal $x+y=48$
(spin $S_{48}$). When we pin $S_{48}=\sigma\in\{-1,+1\}$, we restrict
the maximum \eqref{eq:tilemax} on tiles meeting $x+y=48$ to assignments
with $S_{48}=\sigma$, substitute $S_{48}=\sigma$ directly into
\eqref{eq:global}, and omit coordinate $S_{48}$ from the unpinned line
space below. Treating $S_{48}=-1$ and $S_{48}=+1$ separately resolves
such profiles in two branches without refining $H_5$.

\paragraph{Projection onto $\ker E$.}
Choose a vector $d\in\RR^{292}$ and put $M=\diag(d)-A$. Because
$v_j^2=1$, we may replace $v\tr A v$ by $\sum_j d_j-v\tr M v$. For a
profile $s=Ev$ (and fixed $S_{48}=\sigma$ when pinned), let $w=E^+s$ put
the mean spin $s_i/h_i$ on each line of block $i$, $\sigma$ on $S_{48}$
if pinned, and zero on all remaining diagonal lines. Choose a matrix $N$
with orthonormal columns spanning $\ker E$ (and orthogonal to $S_{48}$
when pinned), using Helmert contrasts inside each axis block and standard
coordinate vectors on unpinned diagonals. Then
\[
 v=w+Ny,\qquad w\perp Ny,\qquad \norm{y}^2=292-\norm{w}^2\le292.
\]
Write $G=N\tr M N$, $b(s)=N\tr(a-Mw)$, and
$q_0(s)=c_0+\sum_jd_j+2a\tr w-w\tr M w$.

\begin{lemma}[Projected quadratic certificate]\label{lem:project}
If $G$ is positive definite then every colouring with profile $s$ (and
$S_{48}=\sigma$ if pinned) satisfies
\[
 \min\{W(v),B(v)\}\le pW(v)+(1-p)B(v)
 \le q_0(s)+ b(s)\tr G^{-1} b(s).
\]
The right-hand side is a quadratic polynomial in $s$.
\end{lemma}
\begin{proof}
Substitution into \eqref{eq:global} leaves
$q_0(s)+2b(s)\tr y-y\tr G y$. Completing the square at $y=G^{-1}b(s)$
gives the global maximum $b(s)\tr G^{-1}b(s)$ over real $y$. Finally $w$
is affine in $s$ and $b(s)$ is affine in $s$.
\end{proof}

At a fixed profile the condition $t\ge b(s)\tr G^{-1}b(s)$ for $G\succ0$
is equivalently the linear matrix inequality
$\bigl(\begin{smallmatrix}G&b(s)\\ b(s)\tr&t\end{smallmatrix}\bigr)\succeq0$.
Only the restriction of $M$ to $\ker E$ must have positive curvature, and
the same $G$ serves every profile of that partition. Because $T_{19}$ is
palindromic, an unpinned $H_5$ certificate produces a quadratic polynomial
in $s\in\RR^{10}$ that can be evaluated across all $16$ images under
$G_{16}$ of every surviving canonical orbit.

\paragraph{Finding candidates.}
Certificate search is entirely outside the trusted computing base. The
production GPU generator fits $(F_e,d,p)$ to batches of surviving orbits
using batched L-BFGS on a log-sum-exp smoothing of the
\emph{single-square} ($1\times1$) objective plus a trace-inverse barrier
$+\mu\operatorname{tr}(G^{-1})$ evaluated via Schur complement, then
quantises $F_e$ to $8$--$16$ bit delta-bitplane coefficients (with
per-channel scales) before archiving.
The $T_{19}$ tile bound \eqref{eq:tilemax} strengthens the resulting
coefficients during evaluation and audit. During replay, the CPU verifier
decodes the raw quantised numbers, takes the exact maxima in
\eqref{eq:tilemax}, and reconstructs the quadratic bound from scratch.

\subsection{Population-constrained unary line transfer (\texttt{pop0})}\label{sec:pop0}
For a handful of borderline $H_5$ orbits, a $16$-bit dyadic base
certificate is sharpened directly at a fixed $H_5$ population vector
$\mathbf{u}=(u_r,u_c)\in\mathbb{Z}_{\ge0}^{10}$ without refining the
block partition. Let $\Delta=2^{23}=8{,}388{,}608$, and suppose $F_e$ and
$p$ are exact dyadic rationals whose denominators divide $\Delta$
(specifically $F_e=F_{q,e}/d_{\mathrm{dyad}}$ with
$d_{\mathrm{dyad}}\in\{2^{13},2^{14},2^{15}\}$ and $p=p_{\mathrm{num}}/\Delta$,
all represented exactly in binary64). Write
$\sigma_e(v)=\Delta\bigl(g_p(t_e(v))-F_e\tr m(t_e(v))\bigr)\in\mathbb{Z}$
for the scaled square residual, and
$C_{1\times1}=\sum_e\max_{t\in\{-1,1\}^4}\sigma_e(t)$ for the exact
scaled single-square constant.

\begin{lemma}[Unary line-transfer and $H_5$-population $T_{19}$ saving]\label{lem:pop0}
For each square $e$ and each of its four incident lines
$\ell\in\mathcal{L}(e)$, let $\lambda_{e,\ell}\in\mathbb{Z}$ be arbitrary
integer transfers, and set
\[
 \tilde{\sigma}_e(v)=\sigma_e(v)-\sum_{\ell\in\mathcal{L}(e)}\lambda_{e,\ell}v_\ell,
 \qquad
 L_\ell=\sum_{e\ni\ell}\lambda_{e,\ell}.
\]
Then every line colouring $v\in\{-1,1\}^{292}$ satisfies the exact
identity
\begin{equation}
 \sum_e\sigma_e(v)=\sum_{\ell=1}^{292}L_\ell v_\ell+\sum_e\tilde{\sigma}_e(v).
 \label{eq:unary}
\end{equation}
Consequently, for every $v$ with $H_5$ black-line populations
$\mathbf{u}=(u_0,\dots,u_9)$, we have $\sum_e\sigma_e(v)\le C_{\mathrm{tr},\mathrm{pop}}(\mathbf{u})$,
where
\begin{align}
 C_{\mathrm{tr},\mathrm{pop}}(\mathbf{u})
  &= \sum_{\ell\in\mathrm{diag}}|L_\ell|
     + \sum_{I=0}^{9}\left(\sum_{\ell\in B_I}L_\ell-2\sum_{r=1}^{u_I}L_{I,(r)}\right) \nonumber\\
  &\quad + \sum_{I=0}^{4}\sum_{J=0}^{4}
           \max_{\substack{\mathbf{k}\in\mathrm{Comp}_I(u_I)\\ \mathbf{k}'\in\mathrm{Comp}_J(u_{5+J})}}
           \sum_{a\in\mathcal{A}(I)}\sum_{b\in\mathcal{B}(J)}M_{a,b}(k_a,k'_b).
 \label{eq:pop0bound}
\end{align}
Here $B_0,\dots,B_9$ are the ten $H_5$ axis blocks,
$L_{I,(1)}\le\dots\le L_{I,(h_I)}$ are the sorted values of $L_\ell$ in
$B_I$, $\mathcal{A}(I)$ and $\mathcal{B}(J)$ are the $T_{19}$ sub-blocks
refining row block $I$ and column block $J$, $\mathrm{Comp}_I(u_I)$ is
the set of integer sub-block black-count compositions summing to $u_I$
within the $T_{19}$ widths, and $M_{a,b}(k_a,k'_b)$ is the exact integer
maximum of $\sum_{e\in(a,b)}\tilde{\sigma}_e(v)$ over consistent tile
colourings with $k_a$ black rows and $k'_b$ black columns. The same
inequality holds with $\lambda\equiv0$ (yielding $C_{T_{19},\mathrm{pop}}(\mathbf{u})$)
and without sub-block population constraints (yielding $C_{T_{19}}$).
\end{lemma}
\begin{proof}
Expanding $\sum_e\tilde{\sigma}_e(v)$ and swapping the order of summation
over incident pairs $(e,\ell)$ cancels $\sum_e\sum_{\ell\in\mathcal{L}(e)}\lambda_{e,\ell}v_\ell$
against $\sum_\ell L_\ell v_\ell$, proving \eqref{eq:unary} identically
on every board $v$. On the right-hand side of \eqref{eq:unary}, each
diagonal term satisfies $L_\ell v_\ell\le|L_\ell|$. Inside an axis block
$B_I$ of width $h_I$ having $u_I$ entries equal to $-1$ and $h_I-u_I$
entries equal to $+1$, we have
$\sum_{\ell\in B_I}L_\ell v_\ell=\sum_{\ell\in B_I}L_\ell-2\sum_{\ell\in B_I:\,v_\ell=-1}L_\ell$,
which is maximised by placing $-1$ on the $u_I$ smallest values
$L_{I,(1)},\dots,L_{I,(u_I)}$. Finally, because $T_{19}$ refines $H_5$,
the $T_{19}$ sub-block black counts induced by $v$ inside each
$H_5\times H_5$ macro-block $(I,J)$ belong to
$\mathrm{Comp}_I(u_I)\times\mathrm{Comp}_J(u_{5+J})$, and on each tile
$(a,b)$ the residual sum is bounded by $M_{a,b}(k_a,k'_b)$. Summing over
the $25$ macro-blocks proves $\sum_e\sigma_e(v)\le C_{\mathrm{tr},\mathrm{pop}}(\mathbf{u})$.
\end{proof}

In the verifier (\path{verifier/audit_compact_proof.py} and
\path{verifier/benchmark_step1.py}), a \texttt{pop0} record first audits
the dyadic base certificate in single-square mode
(\texttt{tile\_mode = 0}) to obtain the error-bounded binary64 bound
$U_{1\times1}(s(\mathbf{u}))$. It then computes
\[
 C^*=\min\bigl\{C_{T_{19}},\ C_{T_{19},\mathrm{pop}}(\mathbf{u}),\ C_{\mathrm{tr},\mathrm{pop}}(\mathbf{u})\bigr\}
\]
in exact $64$-bit integers (guarded explicitly at runtime against
overflow: $|\sigma_e|\le10^{10}$, $|\tilde{\sigma}_e|\le10^{11}$,
$|L_\ell|\le10^{13}$, keeping every intermediate sum well below $2^{63}$),
and subtracts
$\max\bigl(0,\,\Delta^{-1}(C_{1\times1}-C^*)-10^{-7}\bigr)$ from
$U_{1\times1}(s(\mathbf{u}))$. Because $U_{1\times1}$ replaces
$\sum_e\Delta^{-1}\sigma_e(v)$ by $\Delta^{-1}C_{1\times1}$ (with its
own binary64 rounding allowance \texttt{c0\_fp\_err}) and the extra
$10^{-7}$ deduction absorbs the binary64 conversion of
$\Delta^{-1}(C_{1\times1}-C^*)$ (rounding error $<10^{-11}$), the
adjusted quantity remains a rigorous upper bound on
$pW(v)+(1-p)B(v)$ for every colouring with $H_5$ population $\mathbf{u}$.

\subsection{Error-bounded binary64 verification and Lean~4 formalisation}
The inverse in Lemma~\ref{lem:project} is never formed explicitly. Write
$u=(1,s\tr)\tr$ and collect the affine map $b(s)$ as $Du$. Let $L$ be a
computed Cholesky factor and $Z$ a computed solution of $LZ=D$. Define
their exact residuals by $R=LL\tr-G$ and $U=D-LZ$. For any such $L,Z$,
\[
 2b(s)\tr y-y\tr G y
 =\norm{Zu}_2^2-\norm{L\tr y-Zu}_2^2+2y\tr Uu+y\tr R y .
\]
Dropping the negative square gives the upper bound for every board with
profile $s$:
\begin{equation}
 q_0(s)+\norm{Zu}_2^2+292\norm{R}_1+
 2\sqrt{292}\left(\norm{U_{:0}}_2+\sum_{i=1}^K h_i\norm{U_{:i}}_2\right).
 \label{eq:cushion}
\end{equation}
Here $U_{:0}$ is the constant column, $|s_i|\le h_i$, and the matrix
$1$-norm bounds the spectral norm of the symmetric matrix $R$.

The C++17 verifier (\path{verifier/kere_tile_engine.cpp}) checks
finiteness and magnitude bounds ($|F|\le4$, $|d|\le16$, $p\in[0,1]$,
$|Z|\le10^6$), computes $c_0$ with Neumaier compensated summation,
requires every Cholesky pivot to exceed $10^{-10}$, adds explicit
a priori Higham binary64 error allowances to the residual norms and
polynomial coefficients (for example
$\gamma_{300}=4\cdot10^{-14}>300\epsilon/(1-300\epsilon)$ for unit
roundoff $\epsilon=2^{-53}$), and steps the final constant term upward
by one ulp with \texttt{std::nextafter}. It is compiled with
\texttt{-O3 -march=native -ffp-contract=off -std=c++17} (no
\texttt{-ffast-math}, no FMA contraction). An orbit is removed only when
its padded quadratic bound is strictly below $350-10^{-6}$, leaving an
additional $10^{-6}$ safety margin beyond all residual and rounding
allowances. As a regression sanity check, every base certificate is also
evaluated at the balanced $349$-queen profile (confirming the quadratic
bound is $\ge349-10^{-7}$, plus raw tile evaluation on the first $16$
base certificates; auxiliary certificates are not checked against this
point).

Appendix~\ref{app:fp64} traces every implemented C++ binary64 allowance
in \path{verifier/kere_tile_engine.cpp} and \path{verifier/whole_board_h5.cpp}
directly to the real-valued hypotheses of \eqref{eq:cushion} for every
supported block partition $(H_r,H_c)$ of $49$.

The accompanying Lean~4 project in \path{lean/} (Lean~4
\texttt{v4.34.0}, pure core with no Mathlib and no external axioms)
machine-checks two specific layers of the argument:
\begin{itemize}
 \item \emph{End-to-end board theorems:} \path{Symmetry.lean} proves the
       canonical $(r,c)$ triangle reduction, and
       \path{RankChargeCore.lean}, \path{RankChargeProof.lean} and
       \path{RankCharge.lean} prove Lemma~\ref{lem:rankcharge} together
       with the exact block-level pruning rule on both row and column
       axes (\path{axisChargeExcludes_sound} and
       \path{colAxisChargeExcludes_sound}).
 \item \emph{Integer algebraic core:} \path{KerESdp.lean} and
       \path{KerET19.lean} verify over $\mathbb{Z}$ (without Mathlib or
       $\mathbb{R}$) $1$D/$2$D disjoint tile summation, the palindromic
       width symmetry \texttt{t19Widths (18 - t) = t19Widths t}, the
       tile-strengthened quadratic majorant, the projection and
       Cholesky-residual algebraic identities, and black-count
       conservation for a single binary subblock split
       (\path{countRange_subblock_split}).
\end{itemize}
The real-valued Helmert basis and $\norm{y}_2^2\le292$ bound (proved in
Section~\ref{sec:projection} and Appendix~\ref{app:fp64}), the $G_{16}$
action on profiles, Lemma~\ref{lem:pop0} (\texttt{pop0}),
Lemma~\ref{lem:flow} (integer flow and Picard--Queyranne cuts), the
binary64 error bounds, and the C++/Python verifier code are not
formalised in Lean~4. The trusted computing base for the upper bound
therefore comprises the Python verifier modules
(\path{audit_compact_proof.py}, \path{compact_archive.py},
\path{gpu_tile_solver.py}, \path{benchmark_step1.py}), the three C++17
libraries (\path{kere_tile_engine.cpp}, \path{whole_board_h5.cpp},
\path{a49_exact_flow.cpp}), NumPy/BLAS, \texttt{zstd}, the C++ compiler,
and the host CPU and OS (operating in standard IEEE-754
round-to-nearest-even mode with subnormals enabled).

\section{An integer test near equality}\label{sec:flow}
The placement in Figure~\ref{fig:board} explains one difficulty with the
weight $p=1/2$. Its two capacities are $349$ and $351$, with mean exactly
$350$. Even an exact upper bound on that mean cannot strictly exclude
$350$ at its profile. The two separate quotas still have to be met.

Consider a node with some row and column labels fixed. Make one vertex
for each square still eligible for white on its axes and one for each
square still eligible for black. A square eligible for both gets two
vertices. Let their respective counts be $n_W,n_B$. Give the colours
positive integer weights $P,Q$ and write $K_0=Pn_W+Qn_B$. Join the
source to each white candidate with capacity $P$ and each black
candidate to the sink with capacity $Q$. For each diagonal and each
unfixed axis line, introduce a line vertex. Route arcs from incident
white vertices to that line and from the line to incident black
vertices, all with capacity $K_0+1$.

\begin{lemma}\label{lem:flow}
For every feasible flow of value $f$, every peaceable placement
compatible with the node satisfies $PW+QB\le K_0-f$, where $W,B$ now
count its occupied squares.
\end{lemma}
\begin{proof}
Place chosen white and unchosen black candidates on the source side of a
cut, and chosen black and unchosen white candidates on the sink side.
Place each line incident to a chosen white candidate on the source side
and each line incident to a chosen black candidate on the sink side.
Peaceability makes these choices consistent, and unused lines may go
on either side. No high-capacity arc crosses the cut. Its capacity is
the total weight of unchosen candidates, $K_0-PW-QB$. Every feasible
flow is bounded by this cut capacity.
\end{proof}

A leaf closes immediately if $K_0-f<350(P+Q)$. Otherwise put
$h=K_0-f-350(P+Q)$. Any placement meeting both quotas can be trimmed to
exactly $350$ of each colour. Its cut then has residual capacity exactly
$h$, since the sum of the forward and reverse residual capacities
leaving a cut equals its capacity minus the flow value. No residual arc
of capacity greater than $h$ can leave the source side. Every strongly
connected component formed by those arcs must therefore lie wholly on
one side. At $h=0$ this is the residual-graph description of minimum
cuts of Picard and Queyranne \cite{PQ}. The C++ verifier
(\path{verifier/a49_exact_flow.cpp}) enumerates component assignments
in exact $64$-bit integer arithmetic, ruling them out by the two
cardinalities or by attacks between chosen colours. A leaf closes when
all assignments are excluded; reaching a search limit leaves the node
open.

For a fixed-axis example, take white rows $0,\ldots,23$
and white columns $[0,11]\cup[24,36]$, with the remaining axes black.
With $P=Q=1$ the integer checker gives $K_0-f=700$. The residual
component test at $h=0$ excludes the pair $(350,350)$ for those fixed
axes. Remaining nodes can be split on one undecided row or column.
The checked tree accounts for both possible labels, propagating the
known block counts, and at each leaf the checker reconstructs its network
and verifies flow capacities and conservation purely in $64$-bit integers.

\section{Exhaustive coverage}\label{sec:coverage}
The standalone verifier (\path{verifier/audit_compact_proof.py})
reconstructs the entire $132$-class canonical $H_5$ bitmask from scratch
in C++ (\path{verifier/whole_board_h5.cpp}) and executes three
exhaustive elimination phases:
\begin{enumerate}
 \item \emph{Rank-charge pre-filter:} Apply Lemma~\ref{lem:rankcharge} to
       every canonical $H_5$ orbit, pruning $5{,}761{,}324$ orbits and
       leaving $946{,}104{,}777$.
 \item \emph{Base $H_5$ $T_{19}$ SDP sweep:} Independently dequantise and
       Cholesky-audit every base $H_5$ certificate in C++ with Higham
       error bounds, run the $349$-board sanity check, and sweep its
       quadratic polynomial across all $16$ $G_{16}$-images of every
       surviving canonical orbit, marking an orbit dead only when some
       image is strictly below $350-10^{-6}$.
 \item \emph{Stage-B endgame verification:} For each remaining canonical
       orbit, decode its exact block populations $(u_r,u_c)$ directly
       from the C++ bitmask engine and verify a closing endgame record of
       one of four forms:
       \begin{itemize}
        \item \texttt{pop0}: an exact $64$-bit dyadic $1\times1$ audit
              sharpened by Lemma~\ref{lem:pop0} via unary line transfer
              and $H_5$-population-constrained $T_{19}$ maximisation
              ($7$ records in the published archive, referencing $7$
              distinct $16$-bit dyadic base certificates with
              $d_{\mathrm{dyad}}=32{,}768$);
        \item \texttt{s48}: two auxiliary $T_{19}$ $H_5$ certificates
              pinned at $S_{48}=-1$ and $S_{48}=+1$, both strictly below
              $350-10^{-6}$ at $(u_r,u_c)$ ($148{,}981$ records);
        \item \texttt{tree}: a recursive block-splitting tree (depth
              $\le12$) where splitting a block of width $w_a+w_b$ and
              black count $u$ requires complete, duplicate-free child
              coverage of every $(u_a,u-u_a)$ with
              $\max(0,u-w_b)\le u_a\le\min(w_a,u)$, terminating at leaves
              closed either by an audited auxiliary $T_{19}$ certificate
              on the refined partition $(H_r,H_c)$ or by an exact
              $64$-bit integer Dinic/Picard--Queyranne stream ($225{,}521$
              trees containing $2{,}630{,}339$ certificate leaves and all
              $18$ Dinic/Picard--Queyranne leaves);
        \item \texttt{dinic}: a top-level exact $64$-bit integer
              Dinic/Picard--Queyranne tree directly on $(H_5,H_5)$
              (supported by the verifier; $0$ top-level records in the
              published archive).
       \end{itemize}
\end{enumerate}
Finally the verifier asserts unconditionally that the C++ bitmask engine
reports zero surviving canonical orbits across all $132$ classes.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose there is a peaceable placement of $350$ queens of each colour on
the $49\times49$ board. Complete its line colouring and map its axis
counts to the canonical triangle $0\le r\le c$, $r+c\le49$. Its class
passes the area test and therefore belongs to the $132$ classes, and its
$H_5$ block populations map under $G_{16}$ to one of the
$951{,}866{,}101$ canonical orbits initialised by the verifier. By
Lemma~\ref{lem:rankcharge} it survives the rank-charge pre-filter. For
every $p\in[0,1]$ its weighted count is at least $350$, so by
Lemma~\ref{lem:project}, \eqref{eq:cushion} and Appendix~\ref{app:fp64}
no audited $T_{19}$ certificate can evaluate below $350-10^{-6}$ on any
$G_{16}$-image of its orbit. At a Stage-B \texttt{pop0} record,
Lemma~\ref{lem:pop0} guarantees that the unary-transferred
population-constrained $T_{19}$ bound remains at least $350$; at an
\texttt{s48} split it satisfies one of $S_{48}=\pm1$; at any recursive
block split it matches a unique legal child $(u_a,u-u_a)$; and at any
exact integer flow leaf it satisfies Lemma~\ref{lem:flow} and the
Picard--Queyranne residual-cut condition. Hence exhaustive replay must
leave at least one surviving orbit. The verified zero-survivor audit in
Section~\ref{sec:record} contradicts this, proving $a(49)\le349$.
Proposition~\ref{prop:board} gives $a(49)\ge349$, so
$a(49)=349<350=\lfloor 7\cdot49^2/48\rfloor$. Combining this with
Proposition~\ref{prop:lb48} establishes that $n=49$ is the smallest
$n\ge1$ with $a(n)<\lfloor 7n^2/48\rfloor$.
\end{proof}

\section{Computational record}\label{sec:record}
The complete proof for all $132$ canonical classes is stored in the
single compressed archive \path{a49_compact_proof.a49z} (schema
\path{a49_compact_v1}, \texttt{zstd}-compressed delta-bitplane
format). Certificates were generated in parallel across NVIDIA A100, L4
and RTX~4090 GPUs; $4{,}486{,}174$ raw base $H_5$ certificates were
merged and set-cover pruned to $4{,}086{,}648$ base sweep certificates
plus $7$ additional $16$-bit dyadic certificates retained because
\texttt{pop0} records reference them (all $4{,}086{,}655$ base
certificates are audited and swept in Stage~1, and those $7$ are also
audited in single-square mode by their \texttt{pop0} records; by bit
width, $15{,}292$ at $8$-bit, $490{,}289$ at $10$-bit, $3{,}533{,}493$ at
$12$-bit and $47{,}581$ at $16$-bit), together with $2{,}922{,}103$ kept
auxiliary $T_{19}$ certificates ($10$ at $8$-bit, $2{,}029{,}031$ at
$10$-bit, $851{,}908$ at $12$-bit and $41{,}154$ at $16$-bit) and $18$
exact integer Dinic/Picard--Queyranne leaf streams in the four tightest
central classes $(24,25)$ ($9$), $(24,24)$ ($6$), $(23,25)$ ($2$) and
$(23,24)$ ($1$).

The standalone pure-CPU zero-trust audit ran from scratch on an AMD
Ryzen~7 9700X (8 cores / 16 threads) with \texttt{g++ 13.3.0}
(\texttt{-O3 -march=native -ffp-contract=off -std=c++17}), zero GPU,
zero CUDA and zero PyTorch. Tables~\ref{tab:audit} and~\ref{tab:timing}
summarise the authoritative receipt
\path{validation/a49_compact_proof.receipt.json}.

\begin{table}[ht]
\centering
\begin{tabular}{lr}
\toprule
Quantity & Verified value \\
\midrule
Archive file & \href{https://huggingface.co/datasets/jasondavies/peaceable-queens-sdp/tree/v1}{\texttt{a49\_compact\_proof.a49z} (\texttt{v1})} \\
Archive size & $193{,}031{,}677{,}779$ bytes ($179.77\,\mathrm{GiB}$) \\
Archive SHA-256 & \texttt{ce6037f9a8ea9f94\dots e8d8ebccd9c39f} \\
Base / auxiliary tile mode & $T_{19}$ (\texttt{tile\_mode = 1}) \\
Canonical $(r,c)$ classes & $132$ \\
Raw $H_5$ profile pairs & $4{,}132{,}252{,}262$ \\
Canonical $G_{16}$ $H_5$ orbits & $951{,}866{,}101$ \\
Pruned by 1D rank-charge (Lemma~\ref{lem:rankcharge}) & $5{,}761{,}324$ \\
Orbits entering base SDP sweep & $946{,}104{,}777$ \\
Base $H_5$ $T_{19}$ certificates audited & $4{,}086{,}655$ \\
Orbits eliminated by base sweep & $945{,}730{,}268$ \\
Stage-B endgame records verified (total) & $374{,}509$ \\
\quad\texttt{pop0} (dyadic unary-transfer $T_{19}$, $d_{\mathrm{dyad}}=2^{15}$) & $7$ \\
\quad\texttt{s48} ($S_{48}=\pm1$ pinned $H_5$ splits) & $148{,}981$ \\
\quad\texttt{tree} (max depth $12$, $2{,}630{,}357$ leaves) & $225{,}521$ \\
\quad\texttt{dinic} (top-level $H_5$; all $18$ are \texttt{tree} leaves) & $0$ \\
Auxiliary $T_{19}$ certs ($297{,}962$ pinned, $2{,}624{,}141$ tree) & $2{,}922{,}103$ \\
Exact 64-bit Dinic / PQ leaf streams verified & $18$ \\
Final surviving canonical orbits & $0$ \\
$349$-board sanity check & Passed (all $4{,}086{,}655$ base certs) \\
\bottomrule
\end{tabular}
\caption{Complete whole-board zero-trust audit summary at target $350$.
Full SHA-256: \texttt{ce6037f9a8ea9f9498f7daa169eedf176a2ac822fd6b81c5bce8d8ebccd9c39f}.}
\label{tab:audit}
\end{table}

\begin{table}[ht]
\centering
\begin{tabular}{lrr}
\toprule
Replay phase (16 CPU threads, AMD Ryzen 7 9700X) & Wall time (s) & Share \\
\midrule
Streaming \texttt{zstd} load \& SHA-256 digest & $361.0$ & $1.2\%$ \\
Error-bounded Cholesky audit of $4{,}086{,}655$ base certs & $3{,}234.8$ & $10.4\%$ \\
Exact $G_{16}$ sweep across $946{,}104{,}777$ orbits & $24{,}991.7$ & $80.6\%$ \\
Stage-B verification ($374{,}509$ records, $2{,}922{,}103$ aux, $18$ Dinic) & $2{,}408.0$ & $7.8\%$ \\
Overhead (self-tests, bitmask init, cleanup) & $11.6$ & $<0.1\%$ \\
\midrule
Total pure-CPU zero-trust audit & $31{,}007.12$ & $100.0\%$ \\
\bottomrule
\end{tabular}
\caption{Wall-clock breakdown of the independent pure-CPU zero-trust replay
($8\,\mathrm{h}\,36\,\mathrm{m}\,47\,\mathrm{s}$ total).}
\label{tab:timing}
\end{table}

\paragraph{Reproducing the audit.}
The repository contains the complete pure-CPU verifier stack
(\path{verifier/}), the Lean~4 formalisation (\path{lean/}), the
explicit lower-bound witness table (\path{validation/lower_bounds_1_49.json}),
the source SHA-256 manifest (\path{validation/verifier_sha256.txt}), the
full audit log (\path{validation/a49_compact_proof.audit.log}), and the
audit receipt (\path{validation/a49_compact_proof.receipt.json}). The
$179.77\,\mathrm{GiB}$ certificate archive is hosted at
\href{https://huggingface.co/datasets/jasondavies/peaceable-queens-sdp/tree/v1}{\nolinkurl{huggingface.co/datasets/jasondavies/peaceable-queens-sdp}}
(tag \texttt{v1}), together with its \texttt{SHA256SUMS}, receipt, and
audit log. Given \path{a49_compact_proof.a49z} in a writable directory (the
streaming loader creates temporary memmaps beside the archive and in
\path{/dev/shm}, using $101.21\,\mathrm{GiB}$ of disk scratch on the
archive's filesystem in addition to the archive, $120.61\,\mathrm{GiB}$
in \path{/dev/shm}, and $8.12\,\mathrm{GiB}$ of RAM during the recorded
replay before automatic cleanup), an independent replay requires
only Python~3 with NumPy, \texttt{g++}, and \texttt{zstd} (and Lean~4
\texttt{v4.34.0} to re-check \path{lean/}):
\begin{verbatim}
  hf download --repo-type dataset jasondavies/peaceable-queens-sdp \
      a49_compact_proof.a49z --revision v1 --local-dir .
  ./verifier/build_and_selftest.sh
  (cd lean && lake build)
  OPENBLAS_NUM_THREADS=1 OMP_NUM_THREADS=1 python3 -u \
      verifier/audit_compact_proof.py ./a49_compact_proof.a49z \
      --threads 16 --receipt-out a49_compact_proof.receipt.json
\end{verbatim}
The self-test script compiles all three C++ shared libraries with strict
IEEE-754 flags, runs all four built-in self-tests, confirms the
$132$-class $951{,}866{,}101$-orbit enumeration and $5{,}761{,}324$-orbit
rank-charge count, and checks every lower-bound witness for
$1\le n\le49$ directly for attacks.

\paragraph{AI transparency statement.}
AI systems produced the computational campaign, the verifier and Lean~4
code, and this manuscript under Jason Davies's direction (OpenAI Codex
generated the initial draft, and Google DeepMind Antigravity / Gemini
executed the completed $T_{19}$ campaign, zero-trust audit, Lean~4
formalisation of $T_{19}$, lower-bound verification for $1\le n\le48$,
and manuscript revision). The mathematical claims rest on the
independently replayable verifier, Lean~4 proofs, and explicit board
witnesses in the accompanying repository.

\clearpage
\appendix
\section{Explicit placements for \texorpdfstring{$1\le n\le48$}{1 <= n <= 48}}\label{app:lb}
For $n=1$ and $n=2$ we have $\lfloor 7n^2/48\rfloor=0$. For each
$3\le n\le48$, Table~\ref{tab:lb48} gives a line colouring in zero-based
coordinates $(x,y)\in\{0,\dots,n-1\}^2$: the white lines are rows
$y<r_0$, columns $x\in[0,c_1)\cup[c_2,c_3)$, sum diagonals $x+y<s_0$,
and difference diagonals $x-y\in D_W$, with all other lines black. All-white and all-black squares are mutually non-attacking,
and column $W/B$ lists the exact counts (a single number when $W=B$),
always satisfying $\min\{W,B\}\ge\lfloor 7n^2/48\rfloor$.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{rrrcrlr@{\quad}rrrcrlr}
\toprule
$n$ & $\lfloor\frac{7n^2}{48}\rfloor$ & $r_0$ & $(c_1,c_2,c_3)$ & $s_0$ & $D_W$ & $W/B$ &
$n$ & $\lfloor\frac{7n^2}{48}\rfloor$ & $r_0$ & $(c_1,c_2,c_3)$ & $s_0$ & $D_W$ & $W/B$ \\
\midrule
3 & 1 & 1 & (1,1,2) & 3 & $[1,2]$ & 1 & 26 & 98 & 13 & (6,13,19) & 26 & $[-9,-1]\cup[8,25]$ & 98 \\
4 & 2 & 2 & (1,2,3) & 4 & $[1,3]$ & 2 & 27 & 106 & 13 & (7,15,21) & 27 & $[-7,1]\cup[10,26]$ & 106 \\
5 & 3 & 2 & (1,2,4) & 5 & $[2,4]$ & 3 & 28 & 114 & 14 & (7,14,21) & 28 & $[-9,0]\cup[11,27]$ & 114 \\
6 & 5 & 3 & (1,3,5) & 6 & $[-2,-1]\cup[3,5]$ & 5 & 29 & 122 & 14 & (7,14,22) & 29 & $[-9,-1]\cup[10,28]$ & 122/123 \\
7 & 7 & 3 & (2,4,5) & 7 & $[-2,0]\cup[3,6]$ & 7 & 30 & 131 & 15 & (7,15,23) & 30 & $[-9,0]\cup[11,29]$ & 131 \\
8 & 9 & 4 & (2,4,6) & 8 & $[-3,-1]\cup[3,7]$ & 10/9 & 31 & 140 & 15 & (8,17,24) & 31 & $[-9,0]\cup\{2\}\cup[12,30]$ & 140 \\
9 & 11 & 4 & (2,4,7) & 9 & $[-4,-1]\cup[4,8]$ & 11 & 32 & 149 & 16 & (8,16,24) & 32 & $[-10,0]\cup[12,31]$ & 149 \\
10 & 14 & 5 & (2,5,7) & 10 & $[-4,-1]\cup[3,9]$ & 14 & 33 & 158 & 16 & (8,16,25) & 33 & $[-10,-1]\cup[11,32]$ & 158/159 \\
11 & 17 & 5 & (3,5,8) & 11 & $[-4,-1]\cup[4,10]$ & 18/17 & 34 & 168 & 17 & (8,17,25) & 34 & $[-12,-1]\cup[11,33]$ & 168 \\
12 & 21 & 6 & (3,6,9) & 12 & $[-3,0]\cup[5,11]$ & 21 & 35 & 178 & 17 & (9,19,27) & 35 & $[-10,1]\cup[13,34]$ & 179/178 \\
13 & 24 & 6 & (3,6,10) & 13 & $[-4,-2]\cup[4,12]$ & 24 & 36 & 189 & 18 & (9,18,27) & 36 & $[-11,0]\cup[13,35]$ & 189 \\
14 & 28 & 7 & (3,7,10) & 14 & $[-5,-1]\cup[4,13]$ & 28 & 37 & 199 & 18 & (9,18,28) & 37 & $[-11,-1]\cup[12,36]$ & 199 \\
15 & 32 & 7 & (4,7,11) & 15 & $[-6,-1]\cup[6,14]$ & 32 & 38 & 210 & 19 & (9,19,28) & 38 & $[-13,-1]\cup[12,37]$ & 210 \\
16 & 37 & 8 & (4,8,12) & 16 & $[-5,0]\cup[7,15]$ & 37 & 39 & 221 & 19 & (10,21,30) & 39 & $[-11,1]\cup[14,38]$ & 222/221 \\
17 & 42 & 8 & (4,8,13) & 17 & $[-5,-1]\cup[6,16]$ & 42 & 40 & 233 & 20 & (10,20,30) & 40 & $[-13,0]\cup[15,39]$ & 233 \\
18 & 47 & 9 & (4,9,14) & 18 & $[-5,0]\cup[7,17]$ & 47 & 41 & 245 & 20 & (11,22,31) & 41 & $[-12,0]\cup\{2\}\cup[15,40]$ & 245 \\
19 & 52 & 9 & (5,9,14) & 19 & $[-6,0]\cup[8,18]$ & 52 & 42 & 257 & 21 & (10,21,32) & 42 & $[-13,0]\cup[15,41]$ & 257 \\
20 & 58 & 10 & (5,10,15) & 20 & $[-6,0]\cup[8,19]$ & 58 & 43 & 269 & 21 & (11,23,33) & 43 & $[-12,1]\cup[15,42]$ & 269 \\
21 & 64 & 10 & (5,10,16) & 21 & $[-6,-1]\cup[7,20]$ & 64 & 44 & 282 & 22 & (11,22,33) & 44 & $[-14,0]\cup[16,43]$ & 282 \\
22 & 70 & 11 & (5,11,16) & 22 & $[-8,-1]\cup[7,21]$ & 70 & 45 & 295 & 21 & (13,25,35) & 45 & $[-12,2]\cup[18,44]$ & 295 \\
23 & 77 & 11 & (6,13,18) & 23 & $[-6,1]\cup[9,22]$ & 77 & 46 & 308 & 23 & (11,23,34) & 46 & $[-16,-1]\cup[15,45]$ & 308 \\
24 & 84 & 12 & (6,12,18) & 24 & $[-7,0]\cup[9,23]$ & 84 & 47 & 322 & 23 & (12,25,36) & 47 & $[-14,0]\cup\{2\}\cup[17,46]$ & 322 \\
25 & 91 & 12 & (6,13,19) & 24 & $[-7,1]\cup[9,24]$ & 91 & 48 & 336 & 24 & (12,24,36) & 48 & $[-15,0]\cup[17,47]$ & 336 \\
\bottomrule
\end{tabular}
\caption{Explicit line-colouring witnesses proving $a(n)\ge\lfloor 7n^2/48\rfloor$
for every $3\le n\le48$ (verified directly by \texttt{verifier/verify\_lower\_bounds.py}).}
\label{tab:lb48}
\end{table}

\section{Binary64 verification of the residual hypotheses}\label{app:fp64}
This appendix shows how the IEEE-754 binary64 checks implemented in
\path{verifier/kere_tile_engine.cpp} (\path{audit_and_contract}) and
\path{verifier/whole_board_h5.cpp} establish every hypothesis of the
real-valued residual bound \eqref{eq:cushion} for \emph{every} supported
block partition $(H_r,H_c)$ of $49$ with $K=k_r+k_c\le48$ (the Lean~4
module \path{KerET19.lean} verifies the underlying algebraic identities
over $\mathbb{Z}$; here we justify the real-valued Helmert decomposition
and floating-point allowances directly). Throughout, unit roundoff is
$u=2^{-53}\approx1.1102\times10^{-16}$; the bounds assume standard
IEEE-754 round-to-nearest-even binary64 arithmetic with subnormals
enabled (no flush-to-zero or denormals-are-zero mode; not queried at
runtime) and compilation with \texttt{-ffp-contract=off} and no
\texttt{-ffast-math}. The standard Higham dot-product constant satisfies
\[
 \gamma_r=\frac{ru}{1-ru},\qquad
 \gamma_{49}\approx5.440\times10^{-15},\qquad
 \gamma_{300}\approx3.331\times10^{-14}<4.0\times10^{-14}=:\Gamma_{300}.
\]
The verifier checks input bounds $p\in[0,1]$, $|F_{e,j}|\le4$,
$|d_k|\le16$, $|Z_{i,j}|\le10^6$, Cholesky pivots $>10^{-10}$, and
\texttt{total\_cushion} $\le0.25$ before accepting any certificate.

\paragraph{1. Exact assembly of $M$ and universal Helmert norms.}
Let $N_E\in\RR^{292\times m}$ denote the \emph{exact} orthonormal basis
of $\ker E$ (with $S_{48}$ omitted when pinned, so $m\le290$) formed by
exact Helmert contrasts inside each block of width $h\le49$ and exact
standard unit vectors on unpinned diagonals, and let $E^+$ be the exact
block-mean lift ($w=p_0+E^+s$, $v=w+N_Ey$, $\norm{y}_2^2\le292$).
Because any two distinct board lines intersect in at most one square,
every off-diagonal entry of $M=\diag(d)-A$ comes from a single square
coefficient $-\frac{1}{2}F_{e,j}$ (multiplying by $0.5$ only decrements
the binary64 exponent, with zero mantissa rounding), while diagonal
entries are $M_{kk}=d_k$ directly. Thus $M$ is formed \emph{exactly} in
binary64, and every row or column of $M$ has one diagonal entry of
magnitude at most $16$ and at most $3\cdot49=147$ off-diagonal entries of
magnitude at most $2$, giving
\[
 \norm{M}_1=\norm{M}_\infty\le 16+3\cdot49\cdot2=310.
\]
For every Helmert column $t\in\{1,\dots,h-1\}$ of any block of width
$h\le49$, its $\ell_1$-norm is identically
\[
 \norm{(N_E)_{:,c}}_1=\frac{t}{\sqrt{t(t+1)}}+\frac{t}{\sqrt{t(t+1)}}
 =2\sqrt{\frac{t}{t+1}}\le2\sqrt{\frac{48}{49}}\approx1.9795<2,
\]
and every row $r$ of $N_E$ has $\ell_1$-norm bounded by
$\sqrt{r/(r+1)}+\sum_{t=r+1}^{48}1/\sqrt{t(t+1)}\le3.911<4$. Thus
$\norm{N_E}_1<2$ and $\norm{N_E}_\infty<4$ hold uniformly over all
partitions of $49$. In \texttt{GridGeom::init}, each computed Helmert
entry uses \texttt{scale = 1.0 / std::sqrt(t*(t+1))} (with exact integer
$t(t+1)\le2352$) and \texttt{-t * scale}, so the computed basis
$\widehat{N}_E=N_E+\Delta N$ satisfies
$|\Delta N_{r,c}|\le2.5u|N_{E,r,c}|$ entrywise (verified directly over
all $2\le h\le49$ to be at most $1.788u$), while all diagonal columns
have $\Delta N_{:,c}=0$.

\paragraph{2. Forming $G=N_E\tr M N_E$ (\texttt{kere\_tile\_engine.cpp:835}).}
The verifier forms $T=\operatorname{fl}(M\widehat{N}_E)$ and
$Q^{\mathrm{raw}}=\operatorname{fl}(\widehat{N}_E\tr T)$ using only the
$t+1\le49$ nonzero entries of each Helmert column (copying diagonal
columns without arithmetic), then symmetrises
$\widehat{Q}_E=\operatorname{fl}\bigl(\frac{1}{2}(Q^{\mathrm{raw}}+(Q^{\mathrm{raw}})\tr)\bigr)$.
Writing $\widehat{Q}_E-G=(\widehat{Q}_E-\widehat{N}_E\tr M\widehat{N}_E)+(\widehat{N}_E\tr M\widehat{N}_E-N_E\tr M N_E)$:
\begin{itemize}
 \item \emph{Basis perturbation:}
       $\norm{\Delta N\tr M\widehat{N}_E+N_E\tr M\Delta N}_1
       \le 2\cdot2.5u(1+2.5u)\norm{N_E}_\infty\norm{M}_1\norm{N_E}_1
       \le1.34\times10^{-12}$.
 \item \emph{Projection rounding:} each inner product in $T$ and
       $Q^{\mathrm{raw}}$ has length at most $49$, so
       $\norm{Q^{\mathrm{raw}}-\widehat{N}_E\tr M\widehat{N}_E}_1
       \le(2\gamma_{49}+\gamma_{49}^2)\norm{\widehat{N}_E}_\infty\norm{M}_1\norm{\widehat{N}_E}_1
       \le2.62\times10^{-11}$, and the same bound holds in the
       $\infty$-norm because $\norm{M}_\infty=\norm{M}_1\le310$.
 \item \emph{Symmetrisation:} halving is exact and addition contributes
       at most $u\norm{\widehat{N}_E}_\infty\norm{M}_1\norm{\widehat{N}_E}_1\le2.7\times10^{-13}$.
\end{itemize}
Summing all three terms gives
$\norm{\widehat{Q}_E-G}_1\le2.78\times10^{-11}$ for every supported
partition. The C++ allowance at line~835 adds
$292\cdot17\cdot(4\Gamma_{300}+\texttt{orth\_err})\ge7.94\times10^{-10}$
to the measured Cholesky residual norm, exceeding the proven worst-case
projection and basis error by a factor of $28.7\times$.

\paragraph{3. Cholesky residual $R=LL\tr-PGP\tr$ and solve residual $U=PD-LZ$.}
In Step~5, each lower-triangular entry of $LL\tr-P\widehat{Q}_EP\tr$ is
accumulated over at most $m\le290<300$ products (four-way unrolling
preserves the $\gamma_m<\Gamma_{300}$ Higham bound), so
$|(\operatorname{fl}(LL\tr)-P\widehat{Q}_EP\tr)_{ij}|+\Gamma_{300}(|L||L\tr|+|P\widehat{Q}_EP\tr|)_{ij}$
strictly upper-bounds $|(LL\tr-P\widehat{Q}_EP\tr)_{ij}|$. Taking the
maximum row sum and adding the line~835 allowance establishes
$\norm{R}_1\le\texttt{eps\_Q}$, hence
$y\tr Ry\le\norm{R}_2\norm{y}_2^2\le292\,\texttt{eps\_Q}$.

For the right-hand side $D=N_E\tr[a_{0,\mathrm{eff}},-ME^+]$ in Step~6:
each line meets at most $49$ squares with $|0.5F_{e,j}|\le2$, so
$|\widehat{a}_{0,\mathrm{eff},r}-a_{0,\mathrm{eff},r}|\le98\gamma_{49}+100u\le5.45\times10^{-13}$.
Each column $k$ of $E^+$ puts $\operatorname{fl}(1/h_k)$ on $h_k$
entries (relative error $\le u$); same-axis products $M_{rr}/h_k$ have
only one nonzero term (error $\le2u\cdot16/h_k\le32u$) and cross-axis
or diagonal sums have $|M_{rc}|\le2$ (error $\le2\gamma_{49}+6u$), so
$|(\widehat{ME^+}-ME^+)_{rk}|\le1.16\times10^{-14}$. Multiplying by
$\widehat{N}_E\tr$ ($\norm{N_E}_1<2$, length $\le49$, $|a_{0,\mathrm{eff}}|\le100$)
yields entrywise formation error in $\widehat{D}$ at most
$2.21\times10^{-12}$, whereas \texttt{max\_B\_form\_err} at line~894
adds $292\cdot217\cdot(2\Gamma_{300}+\texttt{orth\_err})\ge5.07\times10^{-9}$
($2{,}295\times$ larger). For each column $c\in\{0,\dots,K\}$ and row
$i$, Step~7 bounds $|(PD-LZ)_{ic}|$ by
$|\operatorname{fl}((P\widehat{D}-LZ)_{ic})|+\Gamma_{300}(|P\widehat{D}_{ic}|+(|L||Z|)_{ic})+\texttt{max\_B\_form\_err}$.
Since $m\le290$, the relative error in forming
$\sqrt{\sum_i r_i^2}$ is below $2\times10^{-14}\ll10^{-6}$, so the
factor $1.000001$ at line~916 strictly upper-bounds $\norm{U_{:c}}_2$,
establishing
$2y\tr Uu\le2\sqrt{292}\bigl(\norm{U_{:0}}_2+\sum_{k=1}^K h_k\norm{U_{:k}}_2\bigr)\le\texttt{eps\_solve}$.

\paragraph{4. Tile constant $c_0$, $q_0(s)$, contraction $Z\tr Z$, and downstream evaluation.}
In Step~2, each square corner polynomial sums $10$ signed terms of
magnitude $\le4$ plus $g_p\in[0,1]$ (total magnitude $\le41$, error
$\le11\cdot41u$ per cell). Inside \path{eval_tile_max}, each $3\times3$
tile groups its at most $9$ cells into difference diagonals ($\le2$
additions), sums at most $3$ diagonal maxima per parity class ($\le2$
additions), and adds the two parity classes ($1$ addition), so every
cell enters at most $5$ tile-level additions; the rounding error per
tile is therefore at most $(9\cdot11+9\cdot5)\cdot41u=144\cdot41u$, or
$\le2.37\times10^{-10}$ across all $361$ tiles. The linear terms of
\texttt{c0\_fp\_err} at line~759 contribute
$2\cdot2401\cdot32\cdot41u\approx6.99\times10^{-10}$ ($2.95\times$
larger) plus $4802u\sum|u_0|$ (exceeding standard and Neumaier
summation errors), leaving the unconditional $+10^{-8}$ term in
\texttt{c0\_fp\_err} completely intact. Propagating the entrywise errors
of $\widehat{a}_{0,\mathrm{eff}}$, $\widehat{E}^+$ and $\widehat{ME^+}$
into $q_0(s)$ across $|s_k|\le h_k$ ($\sum_k h_k=98$) contributes at
most $2.23\times10^{-10}$, covered $44.8\times$ by that $+10^{-8}$ term
alone. In Step~8, \texttt{quad\_fp\_cushion} bounds every dot product in
$W=Z\tr Z$, $2a_{0,\mathrm{eff}}\tr E^+$, and $(E^+)\tr ME^+$ by
$\Gamma_{300}$ times the sum of absolute products weighted by $1,h_k,$
or $h_ih_j$, and \texttt{sum\_dt\_err} covers $\sum_k d_k$.

Finally, \texttt{eval\_poly\_err} (lines~998--1012) adds $10^{-10}$ plus
$4u$ for the final coefficient additions/subtractions and $128u$ times
the absolute polynomial terms across $|s_k|\le h_k$. Both downstream
evaluators stay well inside $128u$: in \path{verifier/whole_board_h5.cpp},
a fast binary32 screen only shortlists candidates and never clears an
orbit until an exact binary64 confirmation of the $K=10$ polynomial
($\le65$ flops per term); in \path{verifier/audit_compact_proof.py},
Stage-B tree leaves evaluate \texttt{bc + sp @ lv + sp @ qm @ sp} in
binary64 ($\le2K+2\le98$ flops per term even at $K=48$). Since
\texttt{total\_cushion} $\le0.25$, rounding error in accumulating the
cushion terms themselves is at most $10^{-13}\ll10^{-10}$. Rounding
\texttt{base\_c} strictly upward with \texttt{std::nextafter(raw\_base, INFINITY)}
completes the binary64 upper bound, and the audit gate $350-10^{-6}$
provides a further $10^{-6}$ margin beyond every allowance above.

\end{document}